\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dom}[1]{\gamma_{\{#1\}}}
\newcommand{\Zcol}{\mathbf{0}}
\newcommand{\ind}{\mathbf{1}}

\title{Exact integer domination on three- and five-row strips}
\author{\href{https://orcid.org/0009-0006-1237-7763}{Chengyi Fang}}
\date{9 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We determine the minimum weight of an integer \(\{3\}\)-dominating function on
\(P_3\square P_n\) and of an integer \(\{2\}\)-dominating function on
\(P_5\square P_n\), for every positive integer \(n\). The values are
\(\lfloor(11n+8)/5\rfloor\) and \(\lfloor(23n+26)/10\rfloor\), respectively,
with nine widths at which the second formula decreases by one. The proofs
combine finite integer computations with induction on the complete vector
of boundary costs. Two saved state vectors per case and a direct enumeration
program make the finite steps reproducible.
\end{abstract}

\section{Open-strip formulas}

Write \(P_n\) for the path on \(n\) vertices and \(N[v]\) for the
closed neighbourhood of \(v\). For an integer \(k\ge 1\), an
integer \(\{k\}\)-dominating function on a graph \(G\) is a function
\(f:V(G)\to\{0,\ldots,k\}\) with \(\sum_{u\in N[v]}f(u)\ge k\) at every
vertex \(v\). Its weight is \(\sum_{v\in V(G)}f(v)\), and \(\dom{k}(G)\)
is the minimum weight. Allowing arbitrary nonnegative integer labels
gives the same minimum, since a label greater than \(k\) can be
decreased to \(k\) without violating any constraint. This is the integer
domination parameter studied in \cite{bhk}. The usual set-valued
\(k\)-domination problem imposes a condition on neighbours of vertices
outside the set. Here the constraint uses the closed neighbourhood of
every vertex.

\begin{theorem}\label{thm:formulas}
For every positive integer \(n\),
\[
\begin{aligned}
\dom{3}(P_3\square P_n)&=\left\lfloor\frac{11n+8}{5}\right\rfloor,\\
\dom{2}(P_5\square P_n)&=\left\lfloor\frac{23n+26}{10}\right\rfloor
                         -\ind_{\{n\in E\}},\\
E&=\{2,3,5,6,8,9,12,15,18\}.
\end{aligned}
\]
\end{theorem}

Lee and Liu obtained the integer \(\{2\}\)-domination numbers for
one- and two-row grids, an upper bound for three rows, and a column
algorithm \cite{ll}. They proposed extending the computation to
arbitrary positive demands. For the three- and four-row cases at
demand two, MathDB contributors posted finite-state induction
certificates \cite{mathdbthree,mathdbfour}, and the trureturing project
records Lean proofs of the Lee--Liu conjectures
\cite{tru3,tru4}. We use the full-state induction method for the
different parameter pairs in Theorem~\ref{thm:formulas}.

The five-row formula concerns two open ends. The companion
cylinder paper gives the optimum on \(P_5\square C_n\), classifies its
minimum-density labelings, and bounds the number of exceptional
windows in an optimal open labeling \cite{cyl}. The optimum on the
open strip depends on the end constraints. At \(n=5\) the open optimum
is \(13\) and the cylinder optimum is \(12\).
The proof here computes the optimum at every open width.

\section{The boundary recurrence}

For height \(m\) and demand \(k\), let \(\mathcal C=\{0,\ldots,k\}^m\)
be the column space and \(w(b)=\sum_{i=1}^m b_i\).
With \(b_0=b_{m+1}=0\), define
\[
Q(a,b,c)\quad\Longleftrightarrow\quad
a_i+b_{i-1}+b_i+b_{i+1}+c_i\ge k
\quad(1\le i\le m).
\]
For a labeling with columns \(x_1,\ldots,x_n\), put
\(x_0=x_{n+1}=\Zcol\). The condition for the whole grid is
\(Q(x_{j-1},x_j,x_{j+1})\) for every \(1\le j\le n\).
The same padding convention applies when the strip has one column.

A prefix of \(j\) columns is admissible when its first \(j-1\)
columns satisfy their constraints. Let \(V_j(a,b)\) be the
minimum weight of such a prefix ending in the pair \((a,b)\), or
\(+\infty\) if there is no such prefix. At \(j=1\), the first member
of the pair is the left padding. Thus
\begin{align}
V_1(a,b)&=
 \begin{cases} w(b) & a=\Zcol,\\+\infty & a\ne\Zcol,\end{cases}
 \label{eq:initial}\\
V_{j+1}(b,c)&=w(c)+\min_{a:Q(a,b,c)}V_j(a,b),\label{eq:transfer}\\
\dom{k}(P_m\square P_j)&=\min_{a,b:Q(a,b,\Zcol)}V_j(a,b).
\label{eq:terminal}
\end{align}
Appending \(c\) requires that \(b\) satisfy the predicate. Deleting the
last column of an admissible prefix recovers precisely one shorter
prefix and its boundary pair, proving \eqref{eq:transfer}. The terminal
test supplies the only outstanding column constraint, proving
\eqref{eq:terminal}.

\begin{lemma}\label{lem:period}
Suppose the entire vectors satisfy \(V_{N+p}=V_N+d\) for integers
\(N,p\ge1\), with \(+\infty+d=+\infty\). Then
\[
  \dom{k}(P_m\square P_{j+p})=\dom{k}(P_m\square P_j)+d
  \qquad(j\ge N).
\]
\end{lemma}
\begin{proof}
The operator in \eqref{eq:transfer} commutes with adding the same
constant to every entry. Induction gives \(V_{j+p}=V_j+d\) for all
\(j\ge N\). The fixed terminal minimum commutes with the same addition.
\end{proof}

\section{Finite certificates and induction}

The certificate records the initial and final vectors for one period.
The verifier enumerates columns in lexicographic order, with a column
encoded in base \(k+1\) and its top entry most significant. The index
of a state is the index of \(a\) times \(|\mathcal C|\) plus
the index of \(b\). The vectors and the finite checks are as follows.
\[
\begin{array}{@{}ccrrcl@{}}
\toprule
m& k & |\mathcal C|^2 & \#\{(a,b,c):Q(a,b,c)\}
  &\text{vector identity}&\text{checked widths}\\
\midrule
3&3&  4096&   230\,325 & V_{24}=V_{19}+11&1,\ldots,24\\
5&2&59\,049&11\,929\,864&V_{40}=V_{30}+23&1,\ldots,40\\
\bottomrule
\end{array}
\]

The accompanying C++17 verifier constructs all predecessor lists
by enumerating triples and testing the \(m\) integer inequalities.
It starts at \eqref{eq:initial}, evaluates \eqref{eq:transfer} and
\eqref{eq:terminal}, and checks the claimed closed form at every
width in the last column of the table. At both recorded widths it
compares the computed vector to the supplied data. Every coordinate
is finite at these widths and the verifier tests each coordinate
difference against the stated increment. The largest possible finite
weight through width \(40\) in these instances is \(400\). The sentinel
\(10^9\) is therefore separated from every finite value, and the
program propagates the sentinel separately.

The direct verifier checks its boundary conventions against
enumeration of vertex labelings. At height three it exhausts widths
\(1,2,3\) and obtains \(3,6,8\). At height five it exhausts widths
\(1,2\) and obtains \(4,6\). This part computes neighbourhood sums
from the edges of the grid.

\begin{proof}[Proof of Theorem~\ref{thm:formulas}]
The finite checks establish the proposed expressions on the
stated initial ranges. The expression at height three increases by
\(11\) when \(n\) increases by \(5\). At height five all exceptional
widths are less than \(30\), and the expression increases by \(23\)
when \(n\ge30\) increases by \(10\). Apply Lemma~\ref{lem:period}
at \(N=19\) and \(N=30\), respectively. Every later width reduces
by the relevant period to an already checked width.
\end{proof}

\paragraph{Data and attribution.}
The \href{https://github.com/F1Justin/MathLab/tree/f03411ed2bd14150cc284fffe4b2cbdcc88d2f42/package2/phase2_work/graph}{28 November 2026 research snapshot}
contains the discovery calculation and the direct enumeration verifier.
The reproduction materials contain that verifier, four exact vectors,
and historical computation outputs. Chengyi Fang initiated, funded and
directed the project and is the contact for corrections. AI systems
developed the proof and software, reviewed them in separate contexts,
and prepared the manuscript. The project sponsor has not independently
checked the proof. The finite results are checked by integer programs.

\end{document}